\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={False-name splitting in weighted voting games: the Gafni-Lavi-Tennenholtz conjecture when every identity weighs at least half the number of unit voters},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Bet}{\mathrm{Beta}}

\title{False-name splitting in weighted voting games: the Gafni--Lavi--Tennenholtz conjecture when every identity weighs at least half the number of unit voters}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In a weighted voting game with $m$ unit-weight voters and strategic players of integer weights, each strategic player may split its weight among false identities. Gafni, Lavi and Tennenholtz conjectured that no combination of splits lowers the strategic players' total Shapley--Shubik value by more than a factor of $2$. We prove this for any number of strategic players and every quota when every identity weighs at least $\lceil m/2\rceil$, with $2$ best possible, and for one player and every quota when every identity weighs at least $\lceil m/3\rceil$, with the factor $(2m+1)/(m+1)$; both proofs use exact computations. For one player and at most three identities we prove the factor $2(m+3)/(m+4)$. For $r$ identities of total weight $a$, if $m\ge a-2r+2$ or at most one identity weighs more than $1$, the identities of any number of players keep at least the proportional share $a/(m+a)$ at every quota from $a-r+1$ to $m+r$.
\end{abstract}

\section{Introduction}

A voter who splits its weight among false names is hard to detect in anonymous settings such as the internet~\cite{ABEP11}; this note asks how much such splitting can lower voting power. A \emph{weighted voting game} $[T;w_1,\dots,w_n]$ has voters with positive integer weights $w_i$ and an integer quota $T$; a coalition wins if its total weight is at least $T$. In a uniformly random order of the voters, the voter whose arrival first brings the running total to at least $T$ is \emph{pivotal}, and the \emph{Shapley--Shubik value}~\cite{SS54} of a voter is the probability that it is pivotal. Gafni, Lavi and Tennenholtz~\cite{GLT21} study games $\{A,m,T\}$ with $m$ \emph{unit voters} of weight $1$ and strategic (``big'') players $i$ of weights $a_i$, $A=(a_i)_i$ (the game before splitting), $1\le T\le m+\sum_i a_i$~\cite[Def.~2.1]{GLT21}. In their false-name game~\cite[Def.~6.1]{GLT21} each strategic player $i$ splits $a_i$ into identities whose weights form a partition of $a_i$; the pooled multiset $B$ of all identities replaces $A$, and player $i$ receives the total value of its identities in $\{B,m,T\}$. We write $\phi_x(A,m,T)$ for the value of a voter of weight $x$ in $\{A,m,T\}$ (voters of equal weight have equal value).

\begin{conjecture}[{Gafni, Lavi and Tennenholtz~\cite[Conj.~6.1]{GLT21}}]\label{conj:GLT}
For every game $\{A,m,T\}$ and every choice of splits with pooled identities $B$,
\[\textstyle\sum_{i}\phi_{a_i}(A,m,T)\;\le\;2\sum_{b\in B}\phi_b(B,m,T).\]
\end{conjecture}

The unit voters never split; the conjecture bounds what the strategic players can lose by splitting. The factor $2$ is the right scale: splitting into identities of weight $1$ costs at most a factor $2$~\cite[Thm.~3.1, Remark~6.1]{GLT21}, and a factor arbitrarily close to $2$ (Corollary~\ref{cor:reduce}(b)). For example, with $m=3$ unit voters and one strategic player of weight $4$ at quota $T=4$, the unsplit player is pivotal in every order, so its value is $1$; split into two identities of weight $2$, the identities are together pivotal with probability $3/5$, a loss by the factor $5/3$ (the example of Theorem~\ref{thm:A}).

Gafni, Lavi and Tennenholtz support the conjecture by an exhaustive search over all games with $m<25$ and $\sum_ia_i<25$~\cite[Sect.~6.2]{GLT21}. They write that they find it hard to prove even in limited settings, and name as an example the quotas $m<T<\sum_b b$, where a single unsplit player has value $1$ and the conjecture asks that the identities keep at least $1/2$~\cite[Sect.~7]{GLT21}. Gafni's thesis-committee slides of September 2023 restate the conjecture as a belief supported by experiments~\cite[slide~47]{Gaf23}.

Throughout, $m$ is the number of unit voters, $B=(b_1,\dots,b_r)$ the pooled identities, $a=\sum_tb_t=\sum_ia_i$, $W=m+a$ the total weight, $1\le T\le W$ the quota, $\Phi_A(T)$ and $\Phi_B(T)$ the total Shapley--Shubik value of the strategic players before and after splitting, and $h=\lceil m/2\rceil$. For one strategic player of weight $a$ we write $\phi=\Phi_A$ and $\Phi=\Phi_B$.

\begin{theorem}[Heavy identities]\label{thm:A}
Let $m\ge1$ and suppose every identity weighs at least $h=\lceil m/2\rceil$. Then $\Phi_A(T)\le2\,\Phi_B(T)$ for any number of strategic players, every choice of splits and every quota $T$. More precisely, if $r\ge2$: $\Phi_A(T)\le\Phi_B(T)$ for $T\le h$ and for $T\ge W+1-h$, and $\Phi_B(T)>1/2$ for $h+1\le T\le W-h$, except when $m=2$ and $B=(1,1)$, where $\Phi_B(T)=1/2$ for every $T$. The constant $2$ cannot be lowered in this class: for every $m\ge1$, one player of weight $m+1$ split into two identities of weights $h$ and $m+1-h$ (both at least $h$) has $\phi/\Phi=(2h+1)/(h+1)$ at $T=m+1$, and $(2h+1)/(h+1)\to2$ as $m\to\infty$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:A} holds for every $m\ge1$, any number of strategic players and every quota $1\le T\le W$, in the model of~\cite{GLT21}: every non-strategic voter has weight $1$, and value is the Shapley--Shubik value. It needs every identity, not only every strategic player, to weigh at least $\lceil m/2\rceil$. The factor $2$ cannot be replaced by a constant below $2$ that does not depend on $m$. This does not give Conjecture~\ref{conj:GLT} when some identity weighs less than $\lceil m/2\rceil$ (for example, when $m\ge3$, for a split into identities of weight~$1$), and it gives no bound on the value of a single strategic player, which can fall by any factor when the others split~\cite[Example~6.2]{GLT21}.

\medskip

\begin{theorem}[One strategic player]\label{thm:B}
Let one player of weight $a$ split into $r$ identities, and let $m\ge0$.
\begin{enumerate}[(a)]
\item If $r\le3$, then $\phi(T)\le\frac{2(m+3)}{m+4}\,\Phi(T)<2\,\Phi(T)$ for every quota $T$.
\item If $r=2$, then $\phi(T)\le\frac{2h+1}{h+1}\,\Phi(T)$ for every quota $T$, with equality for every $m\ge1$ at the split $(h,m+1-h)$ of $a=m+1$ and $T=m+1$.
\item Conjecture~\ref{conj:GLT} holds for one strategic player, every number of unit voters, every split and every quota if and only if it holds at the quotas $m+1\le T\le a$, that is, if and only if the identities keep $\Phi(T)\ge1/2$ there.
\end{enumerate}
\end{theorem}

\begin{theorem}[Proportional share on an interval of quotas]\label{thm:C}
Let $m\ge1$, let $B$ consist of $r\ge1$ identities of total weight $a$, and put $L=a-r=\sum_t(b_t-1)$, the total excess of the identities over weight $1$. Suppose that $m\ge L-r+2$, or that at most one identity has weight at least $2$.
\begin{enumerate}[(a)]
\item $\Phi_B(T)\ge a/(m+a)$ for every quota $L+1\le T\le m+r$. Equality holds at one such quota if and only if it holds at all of them, if and only if every identity has weight $1$, or $m=L-r+2$ and either exactly two identities have weight at least $2$ and these two weights are equal, or every identity has weight $1$ or $2$ and the number of identities of weight $2$ is even.
\item Consequently Conjecture~\ref{conj:GLT} holds at the quotas $L+1\le T\le m+r$ for any number of strategic players; if $m\ge L$, these quotas include every quota $m+1\le T\le a$.
\item For one player, $\phi(T)\le\frac{m+a}{m+1}\,\Phi(T)$ and $\phi(T)<2\,\Phi(T)$ at these quotas, and $(m+a)/(m+1)$ is attained by the split into units at every quota $a\le T\le m+1$ when $a\le m+1$.
\end{enumerate}
\end{theorem}

\paragraph{Scope of Theorem~\ref{thm:C}.} Theorem~\ref{thm:C} holds for every $m\ge1$ and any number of strategic players, at the quotas $L+1\le T\le m+r$ only. The hypothesis $m\ge L-r+2$ cannot be replaced by $m\ge L-r+1$: for $m=1$ and six identities of weight $2$, $\Phi_B(7)=6/7<12/13=a/(m+a)$ (Section~\ref{sec:window}). Independently of the hypothesis, Corollary~\ref{cor:many} gives Conjecture~\ref{conj:GLT} at every quota when $r\ge m$.

\begin{theorem}[Identities of weight at least a third of the number of unit voters]\label{thm:D}
Let $m\ge1$ and suppose every identity weighs at least $\lceil m/3\rceil$.
\begin{enumerate}[(a)]
\item For any number of strategic players and every choice of splits, $\Phi_B(T)\ge(m+1)/(2m+1)>1/2$ at every quota $m+1\le T\le a$; in particular $\Phi_A(T)\le2\,\Phi_B(T)$ there.
\item For one strategic player and every number of identities, $\phi(T)\le\frac{2m+1}{m+1}\,\Phi(T)<2\,\Phi(T)$ at every quota $T$.
\end{enumerate}
The proof rests on two computations in exact arithmetic (Propositions~\ref{prop:small} and~\ref{prop:many}).
\end{theorem}

\paragraph{Scope of Theorem~\ref{thm:D}.} Part~(b) holds for every $m\ge1$, one strategic player, every number of identities and every quota $1\le T\le W$; for several strategic players the theorem gives Conjecture~\ref{conj:GLT} only at the quotas $m+1\le T\le a$ of part~(a), not at $T\le m$ or $T>a$. It needs every identity, not only the player, to weigh at least $\lceil m/3\rceil$. The factor $(2m+1)/(m+1)$ is attained for $m\le3$ (Corollary~\ref{cor:reduce}(b): the split of $a=m+1$ into units, which then weigh $1=\lceil m/3\rceil$); for $m\ge4$ we do not determine the best factor in this class, which is at least the factor $(2h+1)/(h+1)$ of Theorem~\ref{thm:A}. This does not give Conjecture~\ref{conj:GLT} for one player when some identity weighs less than $\lceil m/3\rceil$.

\paragraph{Ideas of the proofs.} A random order lays the voters on the cells $0,\dots,W-1$ of the weight line, each voter on as many cells as its weight, and the voter on cell $T-1$ is pivotal (Section~\ref{sec:prelim}). Fix the order of the identities. The probability that a given cell is covered by a unit voter is a sum, over the number $j$ of identities that precede that voter, of binomial probabilities averaged over a Beta law (Lemma~\ref{lem:gap}).

\emph{Theorem~\ref{thm:A}.} When every identity weighs at least $\lceil m/2\rceil$ and there are $4\le r\le m$ identities, at most two values of $j$ contribute at quotas $m<T\le a$, and two such Beta--binomial terms sum to at most $m/(2m+1)<1/2$ (one identity is an unsplit player, $\Phi_A=\Phi_B$; two or three identities are handled by Proposition~\ref{prop:twothree}, and $r\ge m+1$ by Corollary~\ref{cor:many}); one finite range of parameters is settled by a computation in exact rational arithmetic. At quotas $T\le\lceil m/2\rceil$ the first identity that precedes the $T$-th unit voter is pivotal, and splitting only adds identities.

\emph{Theorem~\ref{thm:D}.} When every identity weighs at least $\lceil m/3\rceil$, at most three values of $j$ contribute; for $4\le r\le30$ their sum is bounded by exact computations, and for $r\ge31$ the terms are coupled through the order statistics of $m$ uniform points and bounded by Gaussian bumps whose centers are separated by the spacings of these points (Lemma~\ref{lem:bump}).

\emph{Theorem~\ref{thm:C}.} It rests on the probability $H(w)$ that some initial segment of a random order of the other voters weighs exactly $w$: a unit voter's value at quota $w+1$ is $H(w)/(m+r)$, and two steps of a recursion over the identities of weight at least $2$ bound $H$ (Theorem~\ref{thm:propshare}).

\emph{Theorem~\ref{thm:B}.} It rests on an induction over the last voter that reduces every quota outside $[m+1,a]$ to the quotas $m'+1$ for all $m'\le m$ and all sub-multisets of the identities (Theorem~\ref{thm:reduce}); the same induction gives Theorem~\ref{thm:D}(b) from part~(a).

\paragraph{Credit and priority.} The false-name game, the conjecture, the duality of Lemma~\ref{lem:basic}(c) for unit voters~\cite[Lemma~G.2]{GLT21} and the last-voter recursion used in Theorem~\ref{thm:reduce}~\cite[Lemma~G.1]{GLT21} are due to Gafni, Lavi and Tennenholtz, as is the theorem that the strategic players together never hold more than twice their proportional share~\cite[Thm.~3.1]{GLT21}, which is the conjecture for splits into units~\cite[Remark~6.1]{GLT21} and is used in Corollary~\ref{cor:window}(b). For a voter of an arbitrary weighted voting game with $n$ voters that splits into two identities, Bachrach and Elkind~\cite[Thms.~4 and~5]{BE08} (see also~\cite[Thms.~5 and~6]{ABEP11}) bound the gain by the factor $2n/(n+1)$ and the loss by the factor $(n+1)/2$, both tight; Lasisi and Allan bound the loss for $r\ge2$ identities by $\binom{n+r-1}{r-1}/r$~\cite[Thm.~2]{LA14} and the gain by $nr/(n+r-1)$~\cite[Thm.~1]{LA14}. With $n=m+1$ these loss factors are at most $2$ only for $m\le2$ (two identities) and $m\le1$ (three identities). To our knowledge, Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C} and~\ref{thm:D} are new. Theorems~\ref{thm:A} and~\ref{thm:B}, and Theorem~\ref{thm:C} for $m\ge L$ at the quotas of $[L+1,m+1]\cup[a,m+r]$, first appeared in version~1 of this note (preprint hexagon:2612.03214v1 on the Hexagon preprint server, hexagonmath.org, 17 December 2026), where Theorem~\ref{thm:A} stated $\Phi_B(T)\ge1/2$ on the middle quotas; Theorem~\ref{thm:C} in its present form and Theorem~\ref{thm:D} first appear in this version.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Cells.} Fix $m\ge0$ unit voters and identities of weights $b_1,\dots,b_r$, $a=\sum b_t$, $W=m+a$. Lay a uniformly random order of all $m+r$ voters on the cells $0,1,\dots,W-1$, each voter occupying as many consecutive cells as its weight. A voter is pivotal at quota $T$ if and only if it occupies cell $c:=T-1$. For example, with $m=2$ and $b=(2,3)$ the order (unit, $2$, unit, $3$) fills the cells $0\mid1,2\mid3\mid4,5,6$, and at $T=3$ the identity of weight $2$ (on cell $2$) is pivotal. Write $\Phi(m,b,T)$ for the total value of the identities (so $\Phi(m,b,T)=\Phi_B(T)$ for $B=b$) and
\[u_c=u_c(m,b)=\Prob(\text{cell } c\text{ is occupied by a unit voter})=1-\Phi(m,b,c+1)\qquad(0\le c\le W-1).\]
For one voter of weight $a$ among $m$ unit voters we write $\phi(m,a,T)=\Phi(m,(a),T)$. The quotas $m+1\le T\le a$, that is, the cells $m\le c\le a-1$, form the \emph{band}.

\begin{lemma}[Facts on values]\label{lem:basic}
\begin{enumerate}[(a)]
\item The values of all voters sum to $1$ for every $1\le T\le W$.
\item A voter of larger weight has at least the value of a voter of smaller weight.
\item Every voter has the same value at quota $T$ and at quota $W+1-T$; equivalently $u_c=u_{W-1-c}$.
\item $\phi(m,a,T)=\#\{j\in\{0,\dots,m\}:T-a\le j\le T-1\}/(m+1)$. In particular $\phi=\min(T,a)/(m+1)$ for $T\le m+1$, and $\phi=1$ for $m+1\le T\le a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Exactly one voter is pivotal in each order. (b) Let $x$ be lighter than $y$, and let $x$ be pivotal in an order, with weight $s<T$ before it. Swapping $x$ and $y$ is a bijection of orders; after the swap the weight before $y$ is $s$ if $y$ came after $x$, and $s-w_y+w_x<s$ if $y$ came before $x$, while the weight up to and including $y$ is at least $s+w_x\ge T$. So $y$ is pivotal after the swap, and the swap maps the orders in which $x$ is pivotal injectively to orders in which $y$ is pivotal. (c) Reversing the order is a bijection of orders; a voter with weight $w$ and weight $w'$ before it is pivotal at $T$ iff $w'<T\le w'+w$, and in the reversed order the weight before it is $W-w'-w$, and $W-w'-w<W+1-T\le W-w'$ iff $w'<T\le w'+w$. (d) The number $j$ of unit voters before the big voter is uniform on $\{0,\dots,m\}$, and the big voter is pivotal iff $j<T\le j+a$.
\end{proof}

\begin{lemma}[Gap decomposition]\label{lem:gap}
Let $m\ge1$, $r\ge1$, and for $0\le y\le m-1$ and $0\le j\le r$ put
\[\pi(y,j)=\binom{y+j}{j}\binom{m-1-y+r-j}{r-j}\Big/\binom{m+r}{r},\]
and $\pi(y,j)=0$ for $y\notin\{0,\dots,m-1\}$. Fix an order $\sigma$ of the identities, let $B_j(\sigma)$ be the total weight of its first $j$ identities, and let the unit voters be interleaved uniformly at random. Then cell $c$ is occupied by a unit voter with probability
\[u_c(\sigma)=\sum_{j=0}^{r}\pi\bigl(c-B_j(\sigma),j\bigr),\qquad\text{and}\qquad u_c=\frac1{r!}\sum_\sigma u_c(\sigma).\]
Moreover, for $0\le y\le m-1$, $\pi(y,j)=\E\bigl[\binom rjX^j(1-X)^{r-j}\bigr]$ with $X\sim\Bet(y+1,m-y)$. If $m\le c\le a-1$, only the terms $1\le j\le r-1$ can be nonzero.
\end{lemma}

\begin{proof}
A uniform order is a uniform \emph{pattern} (which of the $m+r$ positions hold unit voters, one of $\binom{m+r}r$ arrangements) together with an independent uniform order $\sigma$ of the identities. Let $U_j$ be the number of unit voters before the $j$-th identity ($U_0=0$, $U_{r+1}=m$). The unit voters between the $j$-th and the $(j+1)$-th identity occupy the cells $U_j+B_j,\dots,U_{j+1}+B_j-1$. So cell $c$ is occupied by such a voter iff $y:=c-B_j$ satisfies $U_j\le y\le U_{j+1}-1$, that is, iff exactly $j$ identities precede the $(y+1)$-th unit voter. In the patterns where exactly $j$ identities precede the $(y+1)$-th unit voter, that voter is at position $y+j+1$, with $j$ identities among the first $y+j$ positions and $r-j$ among the last $m-1-y+r-j$; there are $\binom{y+j}j\binom{m-1-y+r-j}{r-j}$ such patterns, which gives $\pi(y,j)$; the gaps are disjoint, which gives the sum. For the Beta form give all voters independent uniform arrival times in $[0,1]$: the arrival time $X$ of the $(y+1)$-th unit voter has the $\Bet(y+1,m-y)$ law, and given $X$ each identity precedes it independently with probability $X$. Finally, $j=0$ needs $y=c\le m-1$ and $j=r$ needs $y=c-a\ge0$.
\end{proof}

\begin{corollary}[Many identities]\label{cor:many}
For every $c$, $u_c\le m/(m+r)$. Hence Conjecture~\ref{conj:GLT} holds at every quota whenever the pooled identities number $r\ge m$.
\end{corollary}

\begin{proof}
If $m=0$, then $u_c=0$. If $m\ge1$, by Lemma~\ref{lem:basic}(b) each identity has at least the value $v$ of a unit voter, so by (a) $(m+r)v\le1$ and $u_c=mv\le m/(m+r)$. If $r\ge m$, then $\Phi_B\ge1/2\ge\Phi_A/2$.
\end{proof}

\section{Identities of weight at least half the number of unit voters}\label{sec:half}

In this section and in Appendix~\ref{app:three}, $n=m+1$. For $1\le\alpha\le n-1$ let $X\sim\Bet(\alpha,n-\alpha)$ and, for $r\ge1$ and $0\le k\le r$,
\[P_\alpha(k)=\E\Bigl[\tbinom rkX^k(1-X)^{r-k}\Bigr],\qquad M(k;r)=\max_{p\in[0,1]}\tbinom rkp^k(1-p)^{r-k}=\tbinom rk\frac{k^k(r-k)^{r-k}}{r^r}.\]
By Lemma~\ref{lem:gap}, $\pi(y,j)=P_{y+1}(j)=P_{m-y}(r-j)$ for $0\le y\le m-1$ (as $1-X\sim\Bet(n-\alpha,\alpha)$).

\begin{proposition}[Two and three identities in the band]\label{prop:twothree}
Let $m\ge1$ and $m\le c\le a-1$.
\begin{enumerate}[(a)]
\item If $r=2$, then $u_c\le h/(2h+1)$, with equality for $b=(h,m+1-h)$ and $c=m$.
\item If $r=3$, then $u_c\le\frac{m+2}{2(m+3)}<\frac12$ and $u_c\le\frac m{2m+1}$. The first bound is attained at $m=2$, $b=(1,1,1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:gap} with $r=2$, $u_c=\frac12[\pi(c-b_1,1)+\pi(c-b_2,1)]$ with $\pi(y,1)=2(y+1)(m-y)/((m+1)(m+2))$ for $0\le y\le m-1$ and $\pi(y,1)=0$ otherwise. Over integers $0\le y\le m-1$ the maximum of $(y+1)(m-y)$ is $h^2$ for $m=2h-1$ (at $y=h-1$) and $h(h+1)$ for $m=2h$ (at $y\in\{h-1,h\}$); in both cases $\max_y\pi(y,1)=h/(2h+1)$. For $b=(h,m+1-h)$ and $c=m$ the two arguments $m-b_t$ are $m-h$ and $h-1$, both maximisers. (b) is proved in Appendix~\ref{app:three}.
\end{proof}

At band quotas $\Phi_A\le1$ for any number of strategic players, so Conjecture~\ref{conj:GLT} holds there as soon as the pooled identities satisfy $u_c\le1/2$ for $m\le c\le a-1$; by Proposition~\ref{prop:twothree} this is the case for any number of strategic players with at most three identities in all.

\begin{theorem}[The band for heavy identities]\label{thm:half}
If $m\ge1$ and every identity has weight at least $h$, then $u_c\le m/(2m+1)$ for every $m\le c\le a-1$ and every number $r$ of identities. If $4\le r\le m$, the bound holds for every fixed order $\sigma$ of the identities: $u_c(\sigma)\le m/(2m+1)$.
\end{theorem}

Theorem~\ref{thm:half} is proved in Appendix~\ref{app:three}: for $4\le r\le m$ at most two terms of Lemma~\ref{lem:gap} are nonzero; one term is bounded directly, and two terms by an explicit function, checked by an exact computation for $r\le39$ and by hand for $r\ge40$.

\begin{lemma}[One identity before the pivot cell]\label{lem:oneall}
Let $n\ge3$, $r\ge2$, $s=\lceil n/2\rceil$, and let $\alpha,\beta\ge1$ be integers with $\alpha+\beta\le s$. Then $P_\alpha(r)+P_\beta(1)\le1/2$, with equality only at $n=3$, $r=2$, $\alpha=\beta=1$.
\end{lemma}

Lemma~\ref{lem:oneall} and Theorem~\ref{thm:A} are proved in Appendix~\ref{app:three}: the quotas $T\le h$ by a direct argument, the cells $h\le c\le m-1$ by Lemma~\ref{lem:oneall}, the cells $m\le c\le a-1$ by Theorem~\ref{thm:half}, and the rest by duality.

\section{The proportional share on an interval of quotas}\label{sec:window}

In this section $m\ge1$, the identities are $b_1,\dots,b_r$ ($r\ge1$), $a=\sum b_t$ and $L=a-r=\sum_t(b_t-1)$. Fix one unit voter, the \emph{probe}, and let $V_w$ be the probability that the voters before it weigh exactly $w$. The probe's value at quota $q$ is $V_{q-1}$, and by symmetry of the unit voters and Lemma~\ref{lem:basic}(a), $\Phi(m,b,q)=1-mV_{q-1}$.

\begin{proposition}[Plateau]\label{prop:plateau}
If $m\ge L$, then for every $L\le w\le m$,
\[V_w=\int_0^1(1-p)^{m-1}\prod_{t=1}^r(1-b_tp)\,dp=\sum_{j\ge0}(-1)^j\frac{j!\,e_j(b)}{m(m+1)\cdots(m+j)},\]
where $e_j$ is the $j$-th elementary symmetric polynomial.
\end{proposition}

Proposition~\ref{prop:plateau} is proved in Appendix~\ref{app:ball}. It is kept, with its number, from versions~1 and~2, which used it; it is not used below: Theorem~\ref{thm:propshare} bounds $V_w$ directly, also for $w>m$ and when $m<L$.

\paragraph{The hit function.} The probe is pivotal at quota $w+1$ exactly when the voters before it weigh $w$. Its value is therefore governed by how often the running total of a random order of the other voters lands exactly on $w$; heavy voters make the running total jump over some integers, and the total excess $L$ below measures how much jumping there is. A \emph{configuration} is a finite family of items with positive integer weights $x_i$. Its \emph{excesses} are $g_i=x_i-1$; an item is \emph{heavy} if $g_i\ge1$. For an integer $w\ge0$, the \emph{hit function} $H(w)$ of a configuration is the probability that some initial segment of a uniformly random order of its items has total weight exactly $w$ (the empty segment has weight $0$, so $H(0)=1$). For an item $t$, $H^{-t}$ is the hit function of the configuration without $t$. The \emph{configuration of the probe} consists of the other $m-1$ unit voters and the $r$ identities; it has $\nu:=m+r-1$ items, its total excess is $L$, and its heavy items are the identities of weight at least $2$.

\begin{lemma}[Hit form]\label{lem:hit}
\begin{enumerate}[(a)]
\item For the configuration of the probe, $V_w=H(w)/(\nu+1)$ for every $w\ge0$. Hence $\Phi(m,b,w+1)=1-mH(w)/(m+r)$ and, as $\nu+1+L=m+a$,
\begin{equation}\label{eq:hitequiv}
\Phi(m,b,w+1)\ge\frac a{m+a}\iff H(w)\le\frac{\nu+1}{\nu+L+1}.
\end{equation}
\item For every configuration with $\nu\ge1$ items and every $w\ge0$,
\[1-H(w)=\frac1\nu\sum_{t\text{ heavy}}\ \sum_{i=1}^{\min(g_t,w)}H^{-t}(w-i).\]
\end{enumerate}
\end{lemma}

\begin{theorem}[Proportional share]\label{thm:propshare}
\begin{enumerate}[(a)]
\item Let a configuration have $\nu\ge1$ items, total excess $L$ and $\gamma$ heavy items. If $\gamma\le1$ or $\nu\ge L+1$, then $H(w)\le(\nu+1)/(\nu+L+1)$ for every integer $L\le w\le\nu$. Equality holds at one such $w$ if and only if it holds at all of them, if and only if $\gamma=0$, or $\nu=L+1$ and either $\gamma=2$ and the two heavy items have equal weight, or $\gamma$ is even and every heavy item has weight~$2$.
\item If $m\ge L-r+2$, or at most one identity has weight at least $2$, then $\Phi(m,b,q)\ge a/(m+a)$ for every quota $L+1\le q\le m+r$, with equality exactly in the cases listed in Theorem~\ref{thm:C}.
\end{enumerate}
\end{theorem}

Lemma~\ref{lem:hit}, part~(a) of Theorem~\ref{thm:propshare} and Corollaries~\ref{cor:window} and~\ref{cor:cap} below are proved in Appendix~\ref{app:ball}. Part~(a) is proved by induction on $\gamma$: two applications of Lemma~\ref{lem:hit}(b) express $1-H(w)$ through the hit functions of the configurations without two heavy items, to which the induction hypothesis applies. The hypothesis $\nu\ge L+1$ cannot be dropped: six items of weight $2$ have $\nu=L=6$ and $H(6)=1>7/13$; this is the configuration of the probe for $m=1$ and $b=(2,2,2,2,2,2)$, where $\Phi(1,b,7)=6/7<12/13=a/(m+a)$.

\begin{proof}[Proof of Theorem~\ref{thm:propshare}(b)]
Apply~(a) to the configuration of the probe, which has $\nu=m+r-1\ge1$ items: $\nu\ge L+1$ means $m\ge L-r+2$, $\gamma$ is the number of identities of weight at least $2$, and $w=q-1$ lies in $[L,\nu]$ exactly when $L+1\le q\le m+r$. By~\eqref{eq:hitequiv}, the bound and its equality cases are those of~(a).
\end{proof}

\begin{corollary}\label{cor:window}
Let $m\ge1$.
\begin{enumerate}[(a)]
\item \emph{One strategic player.} If one player of weight $a$ splits into $r$ identities, $L=a-r$, and $m\ge L-r+2$ or at most one identity has weight at least $2$, then for every $T\in[L+1,m+r]$: $\phi(T)\le\frac{m+a}{m+1}\,\Phi(T)$ and $\phi(T)<2\,\Phi(T)$. The factor $(m+a)/(m+1)$ is attained by the split into $a$ units at every $a\le T\le m+1$.
\item \emph{Any number of strategic players.} Let any number of strategic players of weights $A$ split into pooled identities $B$, $r$ in number, $a=\sum A$, $L_B=a-r$. If $m\ge L_B-r+2$, or at most one identity has weight at least $2$, then $\Phi_A(T)\le2\,\Phi_B(T)$ for every $T\in[L_B+1,m+r]$. If $m\ge L_B$, then moreover $\Phi_B(T)\ge a/(m+a)>1/2$ at every quota $m+1\le T\le a$.
\end{enumerate}
\end{corollary}

\begin{corollary}[Capped weights]\label{cor:cap}
Let $1\le T\le W$ and put $b'_t=\min(b_t,T)$, $a'=\sum_tb'_t$ and $L'=a'-r$. Then $\Phi(m,b,T)=\Phi(m,b',T)$. Consequently, if $L'+1\le T\le m+r$, and $m\ge L'-r+2$ or at most one identity has weight at least $2$, then $\Phi(m,b,T)\ge a'/(m+a')$; if moreover $m+1\le T\le a$, then $\Phi(m,b,T)\ge T/(m+T)>1/2$, so that Conjecture~\ref{conj:GLT} holds at the quota $T$ for any number of strategic players with pooled identities $b$.
\end{corollary}

Theorem~\ref{thm:C} is Theorem~\ref{thm:propshare}(b) with Corollaries~\ref{cor:window} and~\ref{cor:many}.

\section{One strategic player}\label{sec:one}

In this section one player of weight $a$ splits into $r$ identities $b$; for a sub-multiset $b'\subseteq b$ we write $\Sigma b'$ for its total weight. Theorem~\ref{thm:B} is Corollary~\ref{cor:three} with Corollary~\ref{cor:reduce}(a); the strict inequality in Theorem~\ref{thm:B}(a) holds since $\Phi\ge r/(m+r)>0$ by Corollary~\ref{cor:many}.

\begin{theorem}[Reduction to the quota $m+1$]\label{thm:reduce}
Let $b$ be a multiset of positive integers, $m_0\ge0$, and let $\rho(0)\le\rho(1)\le\dots\le\rho(m_0)$ satisfy $(m+1)\rho(m)\ge2m$ for $0\le m\le m_0$. Assume
\begin{equation}\tag{BASE}
\rho(m)\,\Phi(m,b',m+1)\ge1\quad\text{for every }b'\subseteq b\text{ and every }m\le m_0\text{ with }\Sigma b'\ge m+1.
\end{equation}
Then $\phi(m,\Sigma b',T)\le\rho(m)\,\Phi(m,b',T)$ for every $b'\subseteq b$, every $m\le m_0$ and every quota $T$ with $T\le m+1$ or $T\ge\Sigma b'$ (for the empty $b'$ we put $\phi=\Phi=0$).
\end{theorem}

In words: if splitting costs at most the factor $\rho(m)$ at the single quota $m+1$, for every smaller number of unit voters and every part of the split, then it costs at most that factor at every quota outside the band. The condition $(m+1)\rho(m)\ge2m$ is used only in case~(i) of the proof.

\begin{proof}
Both $\phi$ and $\Phi$ are invariant under $T\mapsto m+\Sigma b'+1-T$ (Lemma~\ref{lem:basic}(c)), which maps $\{T\ge\Sigma b'\}$ onto $\{T\le m+1\}$; so let $T\le m+1$, and write $b,a,r$ for $b',\Sigma b',|b'|$. We induct on $m+r$; for $r=0$ (empty $b'$, strategic weight $0$) we put $\phi=\Phi=0$, and both sides vanish. There are three cases.

(i) $a<T$. Then $1\le a\le m$, so $L=a-r\le m$ and $L+1\le T\le m+1$; Theorem~\ref{thm:propshare}(b) gives $\Phi\ge a/(m+a)$ (its hypothesis holds: $m\ge L\ge L-r+2$ if $r\ge2$, and there is one identity if $r=1$), and $\phi=a/(m+1)$, so $\phi/\Phi\le(m+a)/(m+1)\le2m/(m+1)\le\rho(m)$.

(ii) $T=m+1\le a$: this is (BASE), since $\phi=1$.

(iii) $T\le m$ and $T\le a$ (so $m\ge1$). Condition on the last voter of the random order, as in~\cite[Lemma~G.1]{GLT21}. The last voter is never pivotal, since the others weigh at least $T$: without a unit voter $m-1+a\ge T$, without identity $t$ $m+a-b_t\ge m\ge T$. Hence
\[(m+r)\,\Phi(m,b,T)=m\,\Phi(m-1,b,T)+\sum_t\Phi(m,b-b_t,T).\]
By induction ($T\le(m-1)+1$ and $T\le m+1$), $\rho(m-1)\Phi(m-1,b,T)\ge\phi(m-1,a,T)=T/m$ and $\rho(m)\Phi(m,b-b_t,T)\ge\min(T,a-b_t)/(m+1)$. We claim $\sum_t\min(T,a-b_t)\ge(r-1)T$. If every $a-b_t\ge T$ the sum is $rT$. Otherwise let $S=\{t:a-b_t<T\}\neq\emptyset$; the sum is $rT-|S|(T-a)-\sum_{t\in S}b_t\ge rT-|S|(T-a)-a=(r-1)T+(|S|-1)(a-T)\ge(r-1)T$. With $\rho(m)\ge\rho(m-1)$,
\[\rho(m)(m+r)\,\Phi(m,b,T)\ge T+\frac{(r-1)T}{m+1}=\frac{(m+r)T}{m+1}=(m+r)\,\phi(m,a,T).\qedhere\]
\end{proof}

\begin{corollary}[The band decides]\label{cor:reduce}
\begin{enumerate}[(a)]
\item Conjecture~\ref{conj:GLT} holds for one strategic player, every $m\ge0$, every split and every quota if and only if $u_c(m,b)\le1/2$ for every $m\ge1$, every multiset $b$ and every $m\le c\le\Sigma b-1$.
\item For one strategic player, $\phi\le\frac{2m+1}{m+1}\Phi$ holds for every $m$, every split and every quota if and only if $u_c(m,b)\le m/(2m+1)$ for every $m\ge1$, every $b$ and every $m\le c\le\Sigma b-1$. The factor $(2m+1)/(m+1)$ is attained by $a=m+1$ split into units at $T=m+1$.
\end{enumerate}
\end{corollary}

\begin{proof}
On the band $\phi=1$, which gives ``only if''. For ``if'' take $\rho\equiv2$, respectively $\rho(m)=(2m+1)/(m+1)$; both are nondecreasing with $(m+1)\rho(m)\ge2m$, (BASE) is the band condition at $c=m$ (and holds for $m=0$, where $\Phi=1$ at $T=1$), Theorem~\ref{thm:reduce} covers $T\le m+1$ and $T\ge a$, and the band condition covers $m+1\le T\le a$ when $m\ge1$; for $m=0$ there are no unit voters, so $\phi=\Phi=1$ at every quota. Attainment: for $m\ge1$, $b=(1^{m+1})$ and $T=m+1$, the equality case of Theorem~\ref{thm:propshare}(b) gives $\Phi=(m+1)/(2m+1)$, while $\phi=1$; for $m=0$, $\phi=\Phi=1$.
\end{proof}

The largest ratio found by the exhaustive search of~\cite[Sect.~6.2]{GLT21} over all games with $m<25$ and $\sum_ia_i<25$ is printed there as $1.958333'$. The split of $a=24$ into units at $m=23$ and $T=24$ lies in that range, and by Corollary~\ref{cor:reduce}(b) its ratio is $47/24=1.958333\ldots$.

\begin{corollary}[Two and three identities, every quota]\label{cor:three}
Let one player split into $r$ identities and let $m\ge0$.
\begin{enumerate}[(a)]
\item If $r=2$, then $\phi\le\frac{2h+1}{h+1}\Phi$ at every quota, with equality for every $m\ge1$ at $b=(h,m+1-h)$ and $T=m+1$.
\item If $r\le3$, then $\phi\le\frac{2(m+3)}{m+4}\Phi$ at every quota.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $\rho(m)=(2h+1)/(h+1)$ is nondecreasing in $m$, and $(m+1)\rho(m)\ge2m$ (for $m=2h$ this is $(2h+1)^2\ge4h(h+1)$, for $m=2h-1$ it is $h(2h+1)\ge(2h-1)(h+1)$). (BASE) holds for sub-multisets of size $2$ by Proposition~\ref{prop:twothree}(a), for size $1$ since then $\Phi=\phi$, and for $m=0$. Theorem~\ref{thm:reduce} and Proposition~\ref{prop:twothree}(a) give every quota for $m\ge1$; for $m=0$ there are no unit voters and $\phi=\Phi=1$ at every quota. Equality: $\phi=1$ and $\Phi=1-h/(2h+1)$ by the equality case of Proposition~\ref{prop:twothree}(a).

(b) $\rho(m)=2(m+3)/(m+4)$ is nondecreasing and $(m+1)\rho(m)\ge2m$. (BASE) and the band: one identity gives $\Phi=\phi$, $m=0$ gives $\Phi=1$ at every quota (no unit voters), three identities by Proposition~\ref{prop:twothree}(b) ($1-\frac{m+2}{2(m+3)}=1/\rho(m)$), two by Proposition~\ref{prop:twothree}(a) ($\frac h{2h+1}\le\frac{m+1}{2(m+2)}\le\frac{m+2}{2(m+3)}$). Theorem~\ref{thm:reduce} gives $T\le m+1$ and $T\ge a$; on the band $\phi=1\le\rho(m)\Phi$.
\end{proof}

\begin{remark}[One unit voter]\label{rem:mone}
For $m=1$ the factor of Corollary~\ref{cor:three}(b) improves from $8/5$ to $3/2$, for every number $r$ of identities: $\phi\le\frac32\Phi$ at every quota, with equality at $b=(1,1)$ and $T=2$ by Corollary~\ref{cor:three}(a). Indeed, take $m_0=1$, $\rho(0)=1$ and $\rho(1)=3/2$ in Theorem~\ref{thm:reduce}: $\rho$ is nondecreasing, $(m+1)\rho(m)\ge2m$ for $m=0,1$, and (BASE) holds, since $\Phi=1$ at $m=0$ and $T=1$, $\Phi=\phi=1$ for a single identity at a band quota, and for $|b'|\ge2$ identities at $m=1$ Corollary~\ref{cor:many} gives $u_1\le1/(|b'|+1)\le1/3$, so $\rho(1)\Phi\ge\frac32\cdot\frac23=1$. The same bound $u_c\le1/(r+1)\le1/3$ gives $\phi=1\le\frac32\Phi$ on the band when $r\ge2$, and $\phi=\Phi$ when $r=1$.
\end{remark}

\section{Identities of weight at least a third of the number of unit voters}\label{sec:third}

In this section $m\ge1$, $h_3=\lceil m/3\rceil$ and $b(j;r,p)=\binom rjp^j(1-p)^{r-j}$. A \emph{chain} for $(m,r)$ consists of one, two or three pairs $(y_i,j_i)$ of integers with $0\le y_i\le m-1$, $1\le j_i\le r-1$, $j_{i+1}=j_i+1$ and $y_i-y_{i+1}\ge h_3$; and $\mathrm{CHAIN}(m,r)$ is the largest value of $\sum_i\pi(y_i,j_i)$ over all chains, with $\pi$ as in Lemma~\ref{lem:gap}.

\begin{theorem}[The band for identities of weight at least $\lceil m/3\rceil$]\label{thm:third}
If $m\ge1$ and every identity has weight at least $h_3$, then $u_c\le m/(2m+1)$ for every $m\le c\le a-1$ and every number $r$ of identities. If $4\le r\le m$, the bound holds for every fixed order $\sigma$ of the identities: $u_c(\sigma)\le\mathrm{CHAIN}(m,r)\le m/(2m+1)$.
\end{theorem}

\begin{lemma}[Chains]\label{lem:chains}
Let $r\ge2$, let every identity have weight at least $h_3$, and let $m\le c\le a-1$. Then for every order $\sigma$ of the identities, $u_c(\sigma)\le\mathrm{CHAIN}(m,r)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:gap}, $u_c(\sigma)=\sum_j\pi(c-B_j,j)$ over the indices $1\le j\le r-1$ with $B_j\in[c-m+1,c]$, an interval of $m$ integers. Since $B_{j+3}-B_j\ge3h_3\ge m$ and $B_j$ increases with $j$, at most three indices contribute, and they are consecutive. For consecutive contributing indices, $y_j=c-B_j$ satisfies $y_j-y_{j+1}=B_{j+1}-B_j\ge h_3$. So the contributing terms are those of a chain, or there are none.
\end{proof}

\begin{proposition}[Four to thirty identities]\label{prop:small}
If $4\le r\le30$ and $m\ge r$, then $\mathrm{CHAIN}(m,r)\le m/(2m+1)$.
\end{proposition}

\begin{proposition}[At least thirty-one identities]\label{prop:many}
Let $G(x)=e^{-62x^2}$ and $\chi(D)=\sup_{x\in\mathbb R}[G(x)+G(D-x)]-1$ for $D\ge0$, let $Z_m\sim\Bet(h_3,m+1-h_3)$, and put $\Psi(m)=(30/31)^{30}\bigl(1+2\,\E\chi(Z_m)\bigr)$. Then $\mathrm{CHAIN}(m,r)\le \Psi(m)$ for every $r\ge31$ and every $m\ge1$, and $\Psi(m)\le m/(2m+1)$ for every $m\ge31$.
\end{proposition}

Both propositions are proved in Appendix~\ref{app:third}, with computations in exact arithmetic. In Proposition~\ref{prop:small}, all chain sums are compared exactly for $m$ below a threshold $m_0(r)\le5279$, and for $m\ge m_0(r)$ a second-order Taylor bound reduces the claim to a maximum over a grid. In Proposition~\ref{prop:many}, $\Psi(m)\le m/(2m+1)$ is verified exactly for $31\le m\le399$ and proved for $m\ge400$.

\begin{proof}[Proof of Theorem~\ref{thm:third}]
For $r\le3$ and for $r\ge m+1$ the bound $u_c\le m/(2m+1)$ holds on the band for arbitrary weights: by Lemma~\ref{lem:gap} for $r=1$, by Proposition~\ref{prop:twothree} for $r=2,3$ (recall $h/(2h+1)\le m/(2m+1)$), and by Corollary~\ref{cor:many} for $r\ge m+1$, since then $m/(m+r)\le m/(2m+1)$. For $4\le r\le m$ use Lemma~\ref{lem:chains} with Proposition~\ref{prop:small} if $r\le30$, and with Proposition~\ref{prop:many} if $r\ge31$ (then $m\ge r\ge31$); $u_c$ is the average of the $u_c(\sigma)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
(a) Theorem~\ref{thm:third} for the pooled identities gives $\Phi_B(T)=1-u_{T-1}\ge(m+1)/(2m+1)$ for $m+1\le T\le a$, and $\Phi_A\le1$. (b) Apply Theorem~\ref{thm:reduce} with $m_0=m$ and $\rho(m')=(2m'+1)/(m'+1)$, which is nondecreasing with $(m'+1)\rho(m')\ge2m'$. (BASE) holds: let $b'\subseteq b$ and $m'\le m$ with $\Sigma b'\ge m'+1$. If $m'=0$, then $\Phi(0,b',1)=1$. If $m'\ge1$, every identity of $b'$ weighs at least $\lceil m/3\rceil\ge\lceil m'/3\rceil$ and $c=m'$ is a band cell of the game with $m'$ unit voters and identities $b'$, so Theorem~\ref{thm:third} gives $\Phi(m',b',m'+1)=1-u_{m'}(m',b')\ge(m'+1)/(2m'+1)=1/\rho(m')$. Theorem~\ref{thm:reduce} now gives $\phi(T)\le\rho(m)\Phi(T)$ for $T\le m+1$ and for $T\ge a$; for $m+1\le T\le a$, $\phi=1$ and part~(a) applies. Finally $\Phi>0$ by Corollary~\ref{cor:many}, so $\rho(m)\Phi<2\Phi$.
\end{proof}

\section{Questions}\label{sec:questions}

\begin{question}
Does $u_c\le1/2$ hold in the band $m\le c\le a-1$ for $r$ identities of arbitrary weights with $4\le r\le m-1$ (Corollary~\ref{cor:many} gives it for $r\ge m$, Theorem~\ref{thm:third} when every identity weighs at least $\lceil m/3\rceil$, and Corollary~\ref{cor:window}(b) when $a-r\le m$)? By Corollary~\ref{cor:reduce}(a) and Proposition~\ref{prop:twothree}, this is equivalent to Conjecture~\ref{conj:GLT} for one strategic player. Does even $u_c\le m/(2m+1)$ hold there for every $r\ge4$, which by Corollary~\ref{cor:reduce}(b) would give the exact worst factor $(2m+1)/(m+1)$ for one player?
\end{question}

\begin{question}
For several strategic players whose identities are not all of weight at least $\lceil m/2\rceil$, is $\Phi_A(T)\le2\Phi_B(T)$ at the quotas $T\le m$? The proof of Theorem~\ref{thm:reduce} uses the explicit value $\min(T,a)/(m+1)$ of a single unsplit player (Lemma~\ref{lem:basic}(d)) to write the induction terms, which the inequality $\sum_t\min(T,a-b_t)\ge(r-1)T$ on the weights then bounds.
\end{question}

\appendix

\section{Proofs for Section 3}\label{app:three}

In this appendix the terms of Lemma~\ref{lem:gap} are bounded above by their largest possible value (P1) or by a multiple of $\alpha/n$ (P2), using:
\begin{enumerate}[({P}1)]
\item $P_\alpha(k)\le M(k;r)$;
\item for $k\ge1$, $P_\alpha(k)\le\lambda_k\,\alpha/n$ with $\lambda_k=\frac rkM(k-1;r-1)$ (where $M(0;0)=1$), because $\binom rkX^k(1-X)^{r-k}=\frac rkX\binom{r-1}{k-1}X^{k-1}(1-X)^{r-k}$ and $\E[Xf(X)]=\frac\alpha n\E f(X')$ with $X'\sim\Bet(\alpha+1,n-\alpha)$;
\item[(F1)] $M(k;r)$ is nonincreasing in $r>k$: $M(k;r+1)/M(k;r)=(1+\frac1{r-k})^{r-k}/(1+\frac1r)^r\le1$;
\item[(F2)] $M(k;r)=M(r-k;r)$, and $M(k+1;r)/M(k;r)=(1+\frac1k)^k/(1+\frac1{r-k-1})^{r-k-1}\le1$ for $1\le k\le\frac{r-1}2$; so $M(k;r)\le M(k_0;r)$ whenever $1\le k_0\le k\le r-k_0$ (if $k\le r/2$, by the ratio bound; otherwise $M(k;r)=M(r-k;r)$ with $k_0\le r-k<r/2$). We use $k_0=1$, $3$ and $4$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:half}]
Plan: $r\le3$ and $r\ge m+1$ follow from earlier results; for $4\le r\le m$ at most two terms of Lemma~\ref{lem:gap} are nonzero; one term is bounded directly, and two terms by a function $F$, checked by an exact computation for $r\le39$ and by hand for $r\ge40$.

For $r=1$ the band is empty of unit cells ($u_c=0$). For $r=2$, Proposition~\ref{prop:twothree}(a) gives $u_c\le h/(2h+1)\le m/(2m+1)$; for $r=3$, Proposition~\ref{prop:twothree}(b); for $r\ge m+1$, Corollary~\ref{cor:many} gives $u_c\le m/(m+r)\le m/(2m+1)$. Let $4\le r\le m$ and fix $\sigma$. The index $j$ contributes to $u_c(\sigma)$ only if $0\le c-B_j\le m-1$ (else $\pi(c-B_j,j)=0$), that is, $B_j\in[c-m+1,c]$, an interval of $m$ integers; then $1\le j\le r-1$. Since $B_{j+2}-B_j\ge2h\ge m$, this interval never holds both $B_j$ and $B_{j+2}$, so at most two indices contribute, and two contributing indices are consecutive.

\emph{One index.} $u_c(\sigma)=\pi(y,j)\le M(j;r)\le M(1;r)\le M(1;4)=27/64<4/9\le m/(2m+1)$ by (P1), (F2), (F1) and $m\ge4$.

\emph{Two indices $j,j+1$.} Let $y=c-B_j$ and $y'=y-w$, where $w\ge h$ is the weight of the $(j+1)$-th identity. With $\alpha=m-y$, $k=r-j$, $\beta=y'+1$, $l=j+1$: $u_c(\sigma)=P_\alpha(k)+P_\beta(l)$, where $\alpha,\beta\ge1$, $k+l=r+1$, $2\le k,l\le r-1$ and $\alpha+\beta=n-w\le n-\lfloor n/2\rfloor=\lceil n/2\rceil$ (note $h=\lfloor n/2\rfloor$). By symmetry let $k\le l$. Since $M(l-1;r-1)=M(k-1;r-1)$, $\lambda_l=\frac kl\lambda_k\le\lambda_k$. By (P1) and (P2), with $x=\alpha/n$, $x'=\beta/n$, $x+x'\le \theta_n:=\lceil n/2\rceil/n$,
\[\begin{aligned}u_c(\sigma)&\le\min(M_k,\lambda_kx)+\min(M_l,\lambda_lx')\le F(r,k,\theta_n)\\&:=\min(M_k,\lambda_k\theta_n)+\min\bigl(M_l,\lambda_l(\theta_n-M_k/\lambda_k)^+\bigr),\end{aligned}\]
where $M_k=M(k;r)$ and $(\cdot)^+=\max(\cdot,0)$; for the second inequality, each unit of the budget $x+x'\le\theta_n$ adds at most $\lambda_l$ to the second term, and adds $\lambda_k\ge\lambda_l$ to the first until $\lambda_kx$ reaches $M_k$, so the middle expression is largest at $x=\min(\theta_n,M_k/\lambda_k)$, $x'=\theta_n-x$.

\emph{$4\le r\le39$: a finite computation.} $\theta_n=1/2$ for even $n$ and $\theta_n=(n+1)/(2n)$, decreasing, for odd $n$, while $m/(2m+1)=(n-1)/(2n-1)$ increases, and $F$ is nondecreasing in $\theta_n$. So once $F(r,k,\theta_n)\le m/(2m+1)$ for all $2\le k\le\lfloor(r+1)/2\rfloor$ at one even and at one odd $n\ge r+1$, it holds at all larger $n$ of that parity. For each $4\le r\le39$ and each parity of $n$ we evaluated $\max_kF(r,k,\theta_n)$ over these $k$ in exact rational arithmetic at $n=r+1,r+2,\dots$ of that parity until it was at most $m/(2m+1)$, which happened by $n=r+5$ in every case. It fails only at the seven pairs $(r,n)$ of Table~\ref{tab:exc}, all with $r\le8$ and $n\le9$. At these pairs we computed exactly the maximum of $\pi(y,j)+\pi(y-w,j+1)$ over $1\le j\le r-2$, $0\le y\le m-1$ and $h\le w\le y$, which covers every two-index configuration. Each maximum (Table~\ref{tab:exc}) is at most $99/140$ times $m/(2m+1)$, with equality only at $r=4$, $n=5$. The program is described in the section `Computations' below.

\emph{$r\ge40$ (so $n\ge41$).} Here $F\le M_k+\lambda_l\theta_n$ with $\theta_n\le21/41$, while $m/(2m+1)\ge40/81$. With $\lambda_l=\frac rlM(k-1;r-1)$, (F1) and (F2): for $k=2$ ($l=r-1$), $F\le M(2;40)+\frac{40}{39}M(1;39)\cdot\frac{21}{41}<0.4735$; for $k=3$, $F\le M(3;40)+\frac{40}{38}M(2;39)\cdot\frac{21}{41}<0.3828$; for $k\ge4$, $r/l<2$ and $F\le M(4;40)+2M(3;39)\cdot\frac{21}{41}<0.4448$. All are below $40/81>0.4938$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{cccccc}
$r$ & $n$ & $m$ & $\max_kF(r,k,\theta_n)$ & exact two-index maximum & $m/(2m+1)$\\\hline
4&5&4&0.48056&$11/35$&$4/9$\\
4&7&6&0.46362&$11/35$&$6/13$\\
5&7&6&0.47414&$65/231$&$6/13$\\
6&7&6&0.47840&$20/77$&$6/13$\\
6&9&8&0.47060&$38/143$&$8/17$\\
7&9&8&0.47297&$1561/6435$&$8/17$\\
8&9&8&0.47426&$166/715$&$8/17$
\end{tabular}
\caption{The pairs $(r,n)$, $4\le r\le39$, $n\ge r+1$, at which the bound $F$ exceeds $m/(2m+1)$ (rounded to five decimals; $8/17=0.470588\ldots$), and the exact maximum of the two-index sum there.}\label{tab:exc}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:twothree}(b)]
Let $r=3$, $m\ge1$ and $m\le c\le a-1$. Let $c'=W-1-c$, also in the band; by Lemma~\ref{lem:basic}(c) we may assume $c\le c'$ and put $\delta=c'-c\ge0$.

\emph{Separation.} By Lemma~\ref{lem:gap}, $u_c=\E_\sigma[\pi(c-B_1,1)+\pi(c-B_2,2)]$, with $B_1$ the weight of the first identity and $B_2=a-{}$(the weight of the last). For $r=3$, $\pi(y,2)=\pi(m-1-y,1)$, so $\pi(c-B_2,2)=\pi(c'-b_{\sigma(3)},1)$. The first and the last identity are each uniform, so $u_c=\frac13\sum_i[\pi(c-b_i,1)+\pi(c'-b_i,1)]$. Put $N=n(n+1)(n+2)$, $\kappa(x)=x(x+1)(n-x)$ for $0\le x\le n$ and $\kappa(x)=0$ otherwise, and $Q=(n+1)^2/4$. Since $\pi(y,1)=3\kappa(m-y)/N$, with $v_i=b_i+m-c$ we get
\[N\,u_c=\sum_{i=1}^3\bigl[\kappa(v_i)+\kappa(v_i-\delta)\bigr],\qquad\sum_iv_i=a+3(m-c)=2m+1+\delta-c\le n+\delta.\]
Also $\kappa(x)\le Qx$ for $0\le x\le n$, and $\kappa(x)\le(2n+1)^3/54$ for all $x$ (AM--GM on $x$, $x+1$, $2n-2x$).

\emph{Lemma P.} For $n\ge2$ and integers $p+q\le n-1$: $\kappa(p)+\kappa(q)\le(n-1)Q$. If $p\le0$ or $q\le0$, this follows from $\max\kappa\le(n-1)Q$: for $n=2$, $\kappa(1)=2\le9/4$; for $n\ge3$, $27(n-1)(n+1)^2-2(2n+1)^3=11n^3+3n^2-39n-29>0$. If $p,q\ge1$ and $p+q=n-1$, then $\kappa(p)+\kappa(q)=(n-1)(p+1)(n-p)\le(n-1)Q$. If $p,q\ge1$ and $p+q<n-1$, note $\kappa(x+1)-\kappa(x)=(x+1)(2n-3x-2)\ge0$ for $x\le(2n-2)/3$; with $q\le p$, raise $q$ to $n-1-p$ if $p>(n-1)/2$, and otherwise raise $p,q$ to $\lceil(n-1)/2\rceil,\lfloor(n-1)/2\rfloor$; all steps are at arguments at most $(n-1)/2$, so $\kappa$ does not decrease, and we are in the previous case.

\emph{Case A: some $v_i\le0$,} say $v_3$. Then both $\kappa$ terms of $i=3$ vanish, and since $b_3\ge1$, $v_1+v_2\le(2m+1+\delta-c)-(1+m-c)=n-1+\delta$. So $v_1+(v_2-\delta)\le n-1$ and $v_2+(v_1-\delta)\le n-1$, and Lemma P twice gives $Nu_c\le2(n-1)Q$, i.e.\ $u_c\le\frac{m(m+2)}{2(m+1)(m+3)}$.

\emph{Case B: all $v_i\ge1$ and $\delta\ge n$.} $\kappa(v)$ and $\kappa(v-\delta)$ are never both nonzero, so $Nu_c\le3(2n+1)^3/54\le2Qn$, as $(2n+1)^3\le9n(n+1)^2$.

\emph{Case C: all $v_i\ge1$ and $\delta<n$.} We show that for $0\le\delta\le n$ and every integer $v\ge0$, $\kappa(v)+\kappa(v-\delta)\le\Lambda v$ with $\Lambda=2Qn/(n+\delta)$; then $Nu_c\le\Lambda\sum v_i\le\Lambda(n+\delta)=2Qn$. Put $\bar v=v-\delta$. (i) If $\bar v\le0$: $\kappa(v)\le Qv\le\Lambda v$ since $\delta\le n$. (ii) If $v\ge n$: $\kappa(v)=0$; $\kappa(\bar v)=0$ if $\bar v>n$, and if $0<\bar v\le n$ then $\kappa(\bar v)\le Q\bar v\le\Lambda(\bar v+\delta)$, which is $\bar v\delta\le n\bar v+2n\delta$. (iii) If $0<\bar v\le v<n$: with $\xi=v-\frac{n-1}2$, $\eta=\bar v-\frac{n-1}2$ we have $(v+1)(n-v)=Q-\xi^2$, so $\kappa(v)+\kappa(\bar v)=Q(v+\bar v)-\xi^2v-\eta^2\bar v$. Multiplying the claim $\kappa(v)+\kappa(\bar v)\le2Qnv/(n+\delta)$ by $n+\delta$ and using $(v+\bar v)(n+\delta)-2nv=(2v-\delta)(n+\delta)-2nv=\delta(2v-n-\delta)$, the claim becomes $Q\delta(2v-n-\delta)\le(n+\delta)(\xi^2v+\eta^2\bar v)$. Here $\xi-\eta=\delta$ and $\zeta:=\xi+\eta$ satisfies $2v-n-\delta=\zeta-1$. If $\delta=0$ or $\zeta\le1$ the left side is at most $0$. Otherwise, with $v=\xi+\frac{n-1}2$, $\bar v=\eta+\frac{n-1}2$, $\xi^2+\eta^2=\frac12(\zeta^2+\delta^2)$ and $\xi^3+\eta^3=\zeta(\xi^2-\xi\eta+\eta^2)=\frac\zeta4(\zeta^2+3\delta^2)$,
\[\xi^2v+\eta^2\bar v=\tfrac{n-1}2(\xi^2+\eta^2)+\xi^3+\eta^3=\tfrac{n-1}4(\zeta^2+\delta^2)+\tfrac \zeta4(\zeta^2+3\delta^2),\]
and with $\zeta^2+\delta^2\ge2\zeta\delta$, $\zeta^2+3\delta^2\ge3\zeta\delta$ and $\zeta>1$, $n\ge2$:
$4(n+\delta)(\xi^2v+\eta^2\bar v)\ge n\zeta\delta(2(n-1)+3\zeta)\ge n\zeta\delta(2n+1)\ge \zeta\delta(n+1)^2\ge4Q\delta(\zeta-1)$.

In Cases B and C, $u_c\le2Qn/N=\frac{n+1}{2(n+2)}=\frac{m+2}{2(m+3)}$, and Case A gives less. Finally $\frac{m+2}{2(m+3)}\le\frac m{2m+1}$ for $m\ge2$; for $m=1$ the window $[c-m+1,c]$ is a single cell, so for each $\sigma$ at most one term of Lemma~\ref{lem:gap} is nonzero, and $\pi(0,j)=1/(r+1)=1/4\le1/3$. At $m=2$, $b=(1,1,1)$, $c=2$: by symmetry of the five voters $u_2=2/5=\frac{m+2}{2(m+3)}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:oneall}]
$P_\alpha(r)=\E X^r=\prod_{i<r}\frac{\alpha+i}{n+i}$ increases with $\alpha$ and decreases with $r$; so take $\alpha=s-\beta$, $1\le\beta\le s-1$.

$r=2$: the claim is $f(\beta):=(s-\beta)(s-\beta+1)+2\beta(n-\beta)\le n(n+1)/2$. Here $f(\beta+1)-f(\beta)=2(n-s-\beta-1)$. For even $n$, $f$ increases up to $\beta=s-1$, where $f=n^2/2<n(n+1)/2$. For odd $n$, $f$ is largest at $\beta=s-1$ (and equally at $\beta=s-2$ if $n\ge5$), where $f=(n^2+3)/2\le n(n+1)/2$, with equality iff $n=3$.

$r=3$: the claim is $\alpha(\alpha+1)(\alpha+2)+3\beta(n-\beta)(n-\beta+1)\le n(n+1)(n+2)/2$. For $n=2s$ the right side minus the left side equals $(s-\alpha)^3+3\alpha^3+3s^2+2s-2\alpha>0$. For $n=2s-1$ and $v=s-\alpha\ge1$ it equals $(v^3+3v^2-v)+6v\alpha+3\alpha^3-3\alpha^2-3\alpha\ge3\alpha^3-3\alpha^2+3\alpha+3>0$.

$r\ge4$: $P_\beta(1)\le M(1;r)\le M(1;4)=27/64$ by (P1), (F1). As $\alpha\le s-1\le(n-1)/2$, $P_\alpha(r)=\E X^r\le\E X^4=\prod_{i<4}\frac{\alpha+i}{n+i}\le\frac{n-1}{2n}\cdot\frac12\cdot\frac{n+3}{2(n+2)}\cdot\frac{n+5}{2(n+3)}=\frac1{16}\Bigl(1+\frac{2n-5}{n^2+2n}\Bigr)\le\frac1{16}\cdot\frac{55}{48}$, the excess being largest at $n=6$ among integers $n\ge3$. And $\frac{27}{64}+\frac{55}{768}=\frac{379}{768}<\frac12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
If $r\le1$ there is no split ($r=0$: no strategic player and $\Phi_A=\Phi_B=0$; $r=1$: one unsplit player), so $\Phi_A=\Phi_B$. Let $r\ge2$. Reversing the order keeps both totals under $T\mapsto W+1-T$ (Lemma~\ref{lem:basic}(c)).

\emph{Outer quotas, $T\le h$.} Then $T\le m$, and every identity and every strategic player weighs at least $h\ge T$. If no identity precedes the $T$-th unit voter, that voter is pivotal; otherwise the first identity is pivotal, as fewer than $T$ unit voters precede it and its weight is at least $T$. So $\Phi_B=\Prob(\text{some identity precedes the $T$-th unit voter})$, and likewise $\Phi_A$ is the probability that some strategic player precedes the $T$-th unit voter. With $m$ unit voters and $\kappa$ further items in a uniform order, this probability does not decrease with $\kappa$ (deleting an item from a uniform order leaves a uniform order), and there are at most $r$ strategic players. So $\Phi_A\le\Phi_B$. By duality the same holds for $T\ge W+1-h$.

\emph{Middle quotas.} We show $u_c\le1/2$ for $h\le c\le W-1-h$; then $\Phi_A\le1\le2\Phi_B$. Since $a\ge2h\ge m$, this range is $[h,m-1]\cup[m,a-1]\cup[a,W-1-h]$, and the third part is the image of the first under $c\mapsto W-1-c$. On $[m,a-1]$ use Theorem~\ref{thm:half}. Let $h\le c\le m-1$ (so $m\ge2$, $n\ge3$) and fix $\sigma$. A contributing index $j$ needs $B_j\le c$, and $B_2\ge2h\ge m>c$, so $j\in\{0,1\}$ and $u_c(\sigma)=\pi(c,0)+[w\le c]\,\pi(c-w,1)$, where $w$ is the weight of the first identity. Here $\pi(c,0)=P_\alpha(r)$ with $\alpha=m-c$, $1\le\alpha\le\lfloor m/2\rfloor$. If $w>c$, then $u_c(\sigma)\le\E X\le\alpha/n<1/2$. If $w\le c$, then $\pi(c-w,1)=P_\beta(1)$ with $\beta=c-w+1\ge1$ and $\alpha+\beta=n-w\le n-h=\lceil n/2\rceil$, and Lemma~\ref{lem:oneall} gives $u_c(\sigma)\le1/2$.

\emph{Strictness.} On $[m,a-1]$, $u_c\le m/(2m+1)<1/2$. On $[h,m-1]$, $u_c(\sigma)<1/2$ for every $\sigma$, unless $w\le c$ and the equality case of Lemma~\ref{lem:oneall} holds: $n=3$, $r=2$, $\alpha=\beta=1$, that is, $m=2$, $c=1$ and $w=1$. As $u_c$ is the average of $u_c(\sigma)$ over the orders $\sigma$, $u_c=1/2$ there needs both identities, each first in some order, to weigh $1$: $B=(1,1)$. By duality the same holds on $[a,W-1-h]$. So $\Phi_B(T)=1-u_{T-1}>1/2$ for $h+1\le T\le W-h$ unless $m=2$ and $B=(1,1)$; in that game all four voters weigh $1$, so each has value $1/4$ and $\Phi_B(T)=1/2$ for every $T$.

\emph{The example.} Here $a=m+1$ and $T=m+1$ is a band quota, so $\phi=1$ by Lemma~\ref{lem:basic}(d), and $\Phi=1-u_m=1-h/(2h+1)=(h+1)/(2h+1)$ by the equality case of Proposition~\ref{prop:twothree}(a). Both identities are heavy, as $m+1-h=\lfloor m/2\rfloor+1\ge h$.
\end{proof}

\section{The plateau formula and the hit bound}\label{app:ball}

\begin{proof}[Proof of Proposition~\ref{prop:plateau}]
Plan: write $V(z)=\sum_wV_wz^w$ as an integral over the probe's arrival time, integrate in closed form, and show that $(1-z)V(z)$ agrees through degree $m$ with a polynomial $D(z)$ of degree at most $L$; so $V_w$ is constant for $L\le w\le m$.

Give the voters independent uniform arrival times. Given the probe's time $p$, every other voter precedes it independently with probability $p$, so with $x=z-1$ and $[b]_z=1+z+\dots+z^{b-1}$,
\[V(z):=\sum_wV_wz^w=\int_0^1(1+px)^{m-1}\prod_t\bigl(1+px[b_t]_z\bigr)\,dp=\sum_{j=0}^rE_j(z)\,x^j\!\int_0^1p^j(1+px)^{m-1}dp,\]
with $E_j(z)=e_j([b_1]_z,\dots,[b_r]_z)$. Substituting $\tau=px$, $x^j\int_0^1p^j(1+px)^{m-1}dp=I_j(x)/x$ with $I_j(x)=\int_0^x\tau^j(1+\tau)^{m-1}d\tau$ (an identity of polynomials in $x$). The function
\[G_j(\tau)=\sum_{i=0}^j(-1)^i\frac{j!}{(j-i)!}\,\frac{\tau^{j-i}(1+\tau)^{m+i}}{m(m+1)\cdots(m+i)}\]
satisfies $G_j'(\tau)=\tau^j(1+\tau)^{m-1}$ (consecutive terms of the derivative cancel), so $I_j(x)=G_j(x)-G_j(0)$ with $G_j(0)=(-1)^jj!/(m\cdots(m+j))$. Multiplying by $1-z=-x$,
\[(1-z)V(z)=D(z)-\sum_jE_j(z)\,G_j(z-1),\qquad D(z)=\sum_j(-1)^j\frac{j!\,E_j(z)}{m(m+1)\cdots(m+j)},\]
and $\deg D\le\deg E_r=L$. Every term of $G_j(z-1)$ is a multiple of $(z-1)^{j-i}z^{m+i}$, hence divisible by $z^m$; the coefficient of $z^m$ in $\sum_jE_j(z)G_j(z-1)$ comes from the terms $i=0$ only and equals $\sum_jE_j(0)(-1)^j/m=\sum_j\binom rj(-1)^j/m=0$ (as $[b]_0=1$, $E_j(0)=\binom rj$). Hence $V_w-V_{w-1}=D_w$ for $0\le w\le m$ (with $V_{-1}=0$), so $V_w=V_{w-1}$ for $L<w\le m$ and $V_L=\sum_{w\le L}D_w=D(1)$. Finally $[b]_1=b$ and $\int_0^1p^j(1-p)^{m-1}dp=j!/(m\cdots(m+j))$ give both expressions for $D(1)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hit}]
(a) The probe's position among the $\nu+1$ voters is uniform, and given that $k$ voters precede it, they are the first $k$ items of a uniformly random order of its configuration. The weights of the initial segments increase strictly with $k$, so at most one $k$ gives weight $w$; summing $\Prob(\text{the first }k\text{ items weigh }w)/(\nu+1)$ over $k$ gives $H(w)/(\nu+1)$. For~\eqref{eq:hitequiv} note $\nu+1=m+r$ and $1-\frac a{m+a}=\frac m{m+a}$. (b) Let $S_t$ be the weight of the items before item $t$. The integer $w$ is not the weight of an initial segment if and only if $S_t<w<S_t+x_t$ for some item $t$, which is then unique and heavy; that is, $S_t=w-i$ with $1\le i\le g_t$ and $w-i\ge0$. So $1-H(w)=\sum_t\sum_{i=1}^{\min(g_t,w)}\Prob(S_t=w-i)$. The position of $t$ among the $\nu$ items is uniform, and given that $k$ items precede it, they are the first $k$ of a uniformly random order of the other items; as in~(a), $\Prob(S_t=y)=H^{-t}(y)/\nu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:propshare}(a)]
Induction on $\gamma$. For $\gamma=0$ every integer of $[0,\nu]$ is the weight of an initial segment, so $H\equiv1$ there, $L=0$, and the bound holds with equality at every $w$. For $\gamma=1$ let $t$ be the heavy item, of excess $g=L$. For $L\le w\le\nu$ and $1\le i\le g$ we have $0\le w-i\le\nu-1$, and the configuration without $t$ consists of $\nu-1$ items of weight $1$, so $H^{-t}(w-i)=1$; Lemma~\ref{lem:hit}(b) gives $1-H(w)=g/\nu>g/(\nu+g+1)$, that is, $H(w)<(\nu+1)/(\nu+L+1)$.

Let $\gamma\ge2$, so that $\nu\ge L+1\ge\gamma+1\ge3$, and let $L\le w\le\nu$. Sums over $t$ and $u$ run over heavy items. As $w\ge L\ge g_t$, Lemma~\ref{lem:hit}(b) gives $1-H(w)=\frac1\nu\sum_t\sum_{i=1}^{g_t}H^{-t}(w-i)$. The configuration without $t$ has $\nu-1\ge1$ items, and $w-i\ge L-g_t\ge g_u$ for every $u\ne t$; so Lemma~\ref{lem:hit}(b), applied to it, gives $H^{-t}(w-i)=1-\frac1{\nu-1}\sum_{u\ne t}\sum_{j=1}^{g_u}H^{-tu}(w-i-j)$, where $H^{-tu}$ is the hit function of the configuration without $t$ and $u$. With $\sum_tg_t=L$,
\[1-H(w)=\frac L\nu-\frac1{\nu(\nu-1)}\sum_{t\ne u}\ \sum_{i=1}^{g_t}\sum_{j=1}^{g_u}H^{-tu}(w-i-j)\qquad(\text{ordered pairs }t\ne u).\]
The configuration without $t$ and $u$ has $\nu''=\nu-2\ge1$ items, total excess $L''=L-g_t-g_u$ and $\gamma-2$ heavy items, and $\nu''-L''=\nu-L-2+g_t+g_u\ge\nu-L\ge1$; so the induction hypothesis applies to it. Each $y=w-i-j$ satisfies $L''\le y\le\nu''$, because $y\ge w-g_t-g_u\ge L''$ and $y\le w-2\le\nu-2$. Hence $H^{-tu}(y)\le(\nu-1)/\Delta_{tu}$ with $\Delta_{tu}=\nu-1+L-g_t-g_u$, and
\[1-H(w)\ \ge\ \frac L\nu-\frac1\nu\sum_{t\ne u}\frac{g_tg_u}{\Delta_{tu}}.\]
Write $\Delta_{tu}=Y_t+Y_u$ with $Y_t=L-g_t+\omega$, $\omega=(\nu-L-1)/2\ge0$; $Y_t\ge1$ as $\gamma\ge2$. By $1/(Y_t+Y_u)\le(1/Y_t+1/Y_u)/4$ and symmetry,
\[\sum_{t\ne u}\frac{g_tg_u}{\Delta_{tu}}\le\frac12\sum_t\frac{g_t(L-g_t)}{L-g_t+\omega}\le\frac12\sum_t\frac{g_t(L-1)}{L-1+\omega}=\frac{L(L-1)}{\nu+L-3},\]
using that $y\mapsto y/(y+\omega)$ is nondecreasing and $L-g_t\le L-1$. Hence
\[1-H(w)\ \ge\ \frac L\nu\Bigl(1-\frac{L-1}{\nu+L-3}\Bigr)=\frac{L(\nu-2)}{\nu(\nu+L-3)}\ \ge\ \frac L{\nu+L+1},\]
because $(\nu-2)(\nu+L+1)-\nu(\nu+L-3)=2(\nu-L-1)\ge0$. This is $H(w)\le(\nu+1)/(\nu+L+1)$.

\emph{Equality.} For $\gamma\ge2$, equality at one $w$ forces equality in each step: $\nu=L+1$ in the last step (then $\omega=0$ and the monotonicity step is exact); all $g_t$ equal to some $\mu$ in the harmonic-mean step; and equality of the induction bound for every pair $t\ne u$ at the points $y$ used. The configuration without $t$ and $u$ has $\gamma-2$ heavy items of excess $\mu$. Since the case of one heavy item is strict, $\gamma=3$ is excluded; $\gamma=2$ is allowed; and for $\gamma\ge4$ the induction hypothesis requires $\nu''=L''+1$, that is, $\mu=1$, and then recursively that $\gamma$ is even. Conversely, in these cases every step is an equality at every $w\in[L,\nu]$: for $\gamma=2$ with equal excesses and $\nu=L+1$, the configuration without the two heavy items consists of items of weight $1$, so $H^{-tu}(y)=1=(\nu-1)/\Delta_{tu}$ at every $y$ used; for $\gamma\ge4$ even, all excesses $1$ and $\nu=L+1$, the configuration without $t$ and $u$ is of the same kind with $\gamma-2$ heavy items, where equality holds at every point of $[L'',\nu'']$ by induction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:window}]
(a) Throughout, $\Phi(T)\ge a/(m+a)$ by Theorem~\ref{thm:propshare}(b). \emph{Case $T\le m+1$.} Here $\phi=\min(T,a)/(m+1)$ by Lemma~\ref{lem:basic}(d). If $T\ge a$, then $\phi/\Phi\le(m+a)/(m+1)<2$ as $a\le T\le m+1$. If $T<a$, then $\phi/\Phi\le T(m+a)/(a(m+1))<(m+a)/(m+1)$, and $T(m+a)=Tm+Ta<am+a(m+1)\le2a(m+1)$ gives $\phi/\Phi<2$. \emph{Case $m+1<T\le a$.} Here $\phi=1$, and $\phi/\Phi\le(m+a)/a$, which is less than $2$ and less than $(m+a)/(m+1)$ as $a>m+1$. \emph{Case $T>m+1$ and $T>a$.} The quota $T'=W+1-T$ satisfies $T'<a$ and $T'<m+1$, and lies in $[L+1,m+r]$, an interval that the map $T\mapsto W+1-T$ preserves; $\phi$ and $\Phi$ take the same values at $T$ and $T'$ (Lemma~\ref{lem:basic}(c); both games have total weight $W$), so the first case applies. For the split into units, $\Phi=a/(m+a)$ (equality case) and $\phi=a/(m+1)$ when $a\le T\le m+1$. (b) By~\cite[Thm.~3.1]{GLT21}, $\Phi_A(T)\le2a/(m+a)$ for every $T$, and Theorem~\ref{thm:propshare}(b) for the pooled multiset $B$ gives $\Phi_B(T)\ge a/(m+a)$ on these quotas. If $m\ge L_B$, the hypothesis of Theorem~\ref{thm:propshare}(b) holds ($m\ge L_B-r+2$ when $r\ge2$; one identity when $r=1$), every quota $m+1\le T\le a$ lies in $[L_B+1,m+r]$ since $m\ge L_B$ and $a=L_B+r\le m+r$, and $a/(m+a)>1/2$ since $a\ge T>m$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cap}]
In any order, let $v$ be the pivotal voter at quota $T$ and $s<T$ the weight before it. Every voter before $v$ weighs less than $T$ and is not changed by the capping, and the capped weight of $v$ is still at least $T-s$. So the same voter is pivotal in the game with weights $b'$, and every voter keeps its value. The bound is Theorem~\ref{thm:propshare}(b) for $b'$, where $b'_t\ge2$ only if $b_t\ge2$. If $T\le a$, then $a'\ge T$ (some $b_t\ge T$, or $a'=a$), so $a'/(m+a')\ge T/(m+T)$, which exceeds $1/2$ when $T\ge m+1$; and $\Phi_A\le1$.
\end{proof}

\section{Proofs for Section 6}\label{app:third}

\begin{lemma}[Three bumps]\label{lem:bump}
Let $G\colon\mathbb R\to[0,1]$ be even and nonincreasing on $[0,\infty)$ with $G(0)=1$, and put $\chi(D)=\sup_x[G(x)+G(D-x)]-1$ for $D\ge0$. Then $\chi$ is nonincreasing, $G(D)\le\chi(D)\le1$, and for all reals $e_1\ge e_2\ge e_3$,
\[G(e_1)+G(e_2)\le1+\chi(e_1-e_2),\qquad G(e_1)+G(e_2)+G(e_3)\le1+\chi(e_1-e_2)+\chi(e_2-e_3).\]
\end{lemma}

\begin{proof}
Put $f(D)=\sup_x[G(x)+G(D-x)]$, so that $\chi=f-1$. Taking $x=0$ gives $f(D)\ge1+G(D)$, and $f\le2$. \emph{Monotonicity.} Let $0\le D\le D'$; if $D'=0$ then $D=D'$, so let $D'>0$, and let $x$ be real. We give $x'$ with $|x'|\le|x|$ and $|D-x'|\le|D'-x|$; then $G(x')+G(D-x')\ge G(x)+G(D'-x)$, and so $f(D)\ge f(D')$. If $0\le x\le D'$, take $x'=xD/D'$: then $0\le x'\le x$ and $0\le D-x'=(D'-x)D/D'\le D'-x$. If $x<0$, take $x'=x$: then $0<D-x\le D'-x$. If $x>D'$, take $x'=x-(D'-D)$: then $D<x'\le x$ and $x'-D=x-D'$. \emph{Two terms.} As $G$ is even, $G(e_1)+G(e_2)=G(e_1)+G((e_1-e_2)-e_1)\le f(e_1-e_2)$. \emph{Three terms.} Put $D_1=e_1-e_2$ and $D_2=e_2-e_3$. If $e_2\ge0$, then $e_1\ge D_1\ge0$, so $G(e_1)\le G(D_1)\le\chi(D_1)$, and $G(e_2)+G(e_3)\le1+\chi(D_2)$. If $e_2<0$, then $e_3<-D_2\le0$, so $G(e_3)\le G(D_2)\le\chi(D_2)$, and $G(e_1)+G(e_2)\le1+\chi(D_1)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Let $4\le r\le30$, $m\ge r$ and $n=m+1$; the thresholds $m_0(r)$ are listed in Table~\ref{tab:thr}.

\emph{Small $m$: $r\le m<m_0(r)$.} By Lemma~\ref{lem:gap}, $\pi(y,j)=N(y,j)/\binom{m+r}r$ with integers $N(y,j)$. For each of the 55{,}198 pairs $(m,r)$ in this range the program computed the largest chain sum $N^*$ of the integers $N(y,j)$ (by running maxima over $y$, row by row) and verified $N^*(2m+1)\le m\binom{m+r}r$ in integer arithmetic. Over these pairs the ratio of $\mathrm{CHAIN}(m,r)$ to $m/(2m+1)$ is largest at $(m,r)=(6,4)$, where $\mathrm{CHAIN}=43/105$ and the ratio is $559/630$.

\emph{Large $m$: $m\ge m_0(r)$.} Then $n\ge100$. Fix a chain $(y_i,j_i)$ and let $X_i\sim\Bet(y_i+1,m-y_i)$, so that $\pi(y_i,j_i)=\E\,b(j_i;r,X_i)$ by Lemma~\ref{lem:gap}. Put $p_i=\E X_i=(y_i+1)/n$; the variance of $X_i$ is $(y_i+1)(m-y_i)/(n^2(n+1))\le1/(4(n+1))$. The second derivative of $p\mapsto b(j;r,p)$ is $r(r-1)\,[b(j-2;r-2,p)-2b(j-1;r-2,p)+b(j;r-2,p)]$ (terms with an index outside $\{0,\dots,r-2\}$ are $0$), of absolute value at most $2r(r-1)$. By Taylor's formula at $p_i$, whose first-order term has mean zero, $|\pi(y_i,j_i)-b(j_i;r,p_i)|\le r(r-1)/(4(n+1))$. Moreover $p_i-p_{i+1}\ge h_3/n\ge(n-1)/(3n)\ge33/100$. Let $\Gamma(r)$ be the supremum of $\sum_ib(j_i;r,p_i)$ over one, two or three reals $p_i\in[0,1]$ with $p_i-p_{i+1}\ge33/100$ and indices $1\le j_i\le r-1$ with $j_{i+1}=j_i+1$. Then
\[\mathrm{CHAIN}(m,r)\le\Gamma(r)+\frac{3r(r-1)}{4(n+1)}\qquad(n\ge100).\]
To bound $\Gamma(r)$ let $K=20000$ and $q_k=(2k+1)/(2K)$ for $0\le k\le K-1$. For $p_i$ as above put $k_i=\min(\lfloor p_iK\rfloor,K-1)$; then $|p_i-q_{k_i}|\le1/(2K)$, and $k_i-k_{i+1}\ge(p_i-p_{i+1})K-1\ge6599$. The derivative of $p\mapsto b(j;r,p)$ is $r\,[b(j-1;r-1,p)-b(j;r-1,p)]$, of absolute value at most $r$. So $\Gamma(r)\le\Delta(r)+3r/(2K)$, where $\Delta(r)$ is the largest value of $\sum_ib(j_i;r,q_{k_i})$ over one, two or three indices $j_i$ as before and integers $0\le k_i\le K-1$ with $k_i-k_{i+1}\ge6599$. The program computed the rational number $\Delta(r)$ exactly, and $n_0(r)=m_0(r)+1$ as the least integer $n\ge100$ with
\[\Delta(r)+\frac{3r}{2K}+\frac{3r(r-1)}{4(n+1)}\le\frac{n-1}{2n-1}.\]
The left side decreases and the right side increases with $n$, so the inequality holds for every $n\ge n_0(r)$, that is, $\mathrm{CHAIN}(m,r)\le m/(2m+1)$ for every $m\ge m_0(r)$.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}{cccc@{\quad\ }cccc@{\quad\ }cccc}
$r$ & $\Gamma^+(r)$ & $m_0(r)$ & $C^{\max}(r)$ & $r$ & $\Gamma^+(r)$ & $m_0(r)$ & $C^{\max}(r)$ & $r$ & $\Gamma^+(r)$ & $m_0(r)$ & $C^{\max}(r)$\\\hline
4 & 0.4222 & 117 & 0.4148 & 13 & 0.3837 & 1006 & 0.3803 & 22 & 0.3782 & 2843 & 0.3751\\
5 & 0.4100 & 168 & 0.4037 & 14 & 0.3827 & 1164 & 0.3794 & 23 & 0.3779 & 3106 & 0.3747\\
6 & 0.4024 & 231 & 0.3968 & 15 & 0.3818 & 1333 & 0.3786 & 24 & 0.3776 & 3381 & 0.3745\\
7 & 0.3971 & 307 & 0.3922 & 16 & 0.3811 & 1513 & 0.3779 & 25 & 0.3773 & 3668 & 0.3742\\
8 & 0.3933 & 394 & 0.3888 & 17 & 0.3804 & 1706 & 0.3773 & 26 & 0.3771 & 3966 & 0.3739\\
9 & 0.3905 & 494 & 0.3863 & 18 & 0.3798 & 1910 & 0.3767 & 27 & 0.3769 & 4276 & 0.3737\\
10 & 0.3882 & 604 & 0.3843 & 19 & 0.3793 & 2126 & 0.3762 & 28 & 0.3767 & 4599 & 0.3735\\
11 & 0.3864 & 727 & 0.3827 & 20 & 0.3789 & 2353 & 0.3758 & 29 & 0.3766 & 4933 & 0.3733\\
12 & 0.3849 & 861 & 0.3814 & 21 & 0.3785 & 2592 & 0.3754 & 30 & 0.3764 & 5279 & 0.3731
\end{tabular}
\caption{For $4\le r\le30$: the bound $\Gamma^+(r)=\Delta(r)+3r/(2K)$ on $\Gamma(r)$ (rounded up), the threshold $m_0(r)$, and the largest value $C^{\max}(r)$ of $\mathrm{CHAIN}(m,r)$ over $r\le m<m_0(r)$ (rounded up).}\label{tab:thr}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:many}]
Let $r\ge31$ and $m\ge1$, write $M_{31}=(30/31)^{30}$, and fix a chain $(y_i,j_i)_{1\le i\le t}$, $t\le3$.

\emph{Coupling.} Let $U_{(1)}<\dots<U_{(m)}$ be the order statistics of $m$ independent uniform points of $[0,1]$, the arrival times of the unit voters in the proof of Lemma~\ref{lem:gap}. Given these, each identity precedes the $(y+1)$-th unit voter independently with probability $U_{(y+1)}$, so $\pi(y,j)=\E\,b(j;r,U_{(y+1)})$ for all $y$ at once, and with $p_i=U_{(y_i+1)}$,
\[\textstyle\sum_i\pi(y_i,j_i)=\E\sum_ib(j_i;r,p_i).\]

\emph{Bumps.} Let $1\le j\le r-1$, $q=j/r$ and $0<p<1$. Then $b(j;r,p)=b(j;r,q)\,e^{-r\,d(p)}$ with $d(p)=q\ln\frac qp+(1-q)\ln\frac{1-q}{1-p}$, and $d(p)\ge2(p-q)^2$: both sides vanish at $p=q$, and the derivative of $d(p)-2(p-q)^2$ is $(p-q)\bigl(\frac1{p(1-p)}-4\bigr)$, which has the sign of $p-q$. Also $b(j;r,q)=M(j;r)\le M(1;r)\le M(1;31)=M_{31}$ by (F2) and (F1) of Appendix~\ref{app:three}. As $r\ge31$, we get $b(j;r,p)\le M_{31}\,G(p-j/r)$ with $G(x)=e^{-62x^2}$, also for $p\in\{0,1\}$, where $b(j;r,p)=0$. Put $e_i=p_i-j_i/r$. Since $j_{i+1}=j_i+1$ and $y_i>y_{i+1}$, we have $e_i-e_{i+1}=S_i+1/r\ge S_i$, where $S_i=U_{(y_i+1)}-U_{(y_{i+1}+1)}\ge0$. By Lemma~\ref{lem:bump} for this $G$, whose function $\chi$ is the one of the statement and is nonincreasing,
\[\textstyle\sum_ib(j_i;r,p_i)\le M_{31}\sum_iG(e_i)\le M_{31}\bigl(1+\sum_{i<t}\chi(S_i)\bigr).\]

\emph{Spacings.} As $y_i\ge y_{i+1}+h_3$, we have $S_i\ge S_i':=U_{(y_{i+1}+1+h_3)}-U_{(y_{i+1}+1)}$. The $m+1$ gaps between consecutive points of $0,U_{(1)},\dots,U_{(m)},1$ are uniformly distributed on the simplex, hence exchangeable; so $S_i'$, a sum of $h_3$ consecutive gaps, has the law of $U_{(h_3)}$, which is the law of $Z_m$. Hence $\E\chi(S_i)\le\E\chi(S_i')=\E\chi(Z_m)$, and as $t\le3$ and $\chi\ge0$, the chain sum is at most $M_{31}(1+2\,\E\chi(Z_m))=\Psi(m)$.

\emph{The bound on $\Psi(m)$ for $31\le m\le399$.} Let $x_i=i/16000$. Since $e^z\ge\sum_{k\le N}z^k/k!$ for $z\ge0$, the numbers $\bar G_i=1\big/\sum_{k\le N}(62x_i^2)^k/k!$ satisfy $G(x_i)\le\bar G_i$; the program evaluates them in fixed-point arithmetic, rounding every term of the sum down and the quotient up. Let $D_s=s/200$ for $0\le s\le200$. In the supremum defining $\chi(D_s)$ one may take $0\le x\le D_s/2$ (the expression is unchanged by $x\mapsto D_s-x$, and for $x<0$ it is at most $G(0)+G(D_s)$). For $x_i\le x\le x_{i+1}\le D_s/2$ we have $G(x)\le\bar G_i$ and $G(D_s-x)\le\bar G_{80s-i-1}$, as $D_s-x\ge x_{80s-i-1}\ge0$. So $\chi(D_s)\le\bar\chi_s:=\max_{0\le i<40s}(\bar G_i+\bar G_{80s-i-1})-1$ for $s\ge1$, and $\chi(D_0)=1=:\bar\chi_0$; as $\chi$ is nonincreasing, $\bar\chi_s$ may be replaced by $\min_{s'\le s}\bar\chi_{s'}$, which makes it nonincreasing in $s$. With $F_s=\Prob(Z_m<D_s)$, which is the probability that at least $h_3$ of $m$ uniform points are below $s/200$, a rational number,
\[\E\chi(Z_m)\le\sum_{s=0}^{199}(F_{s+1}-F_s)\,\bar\chi_s=\bar\chi_{199}+\sum_{s=1}^{199}F_s\,(\bar\chi_{s-1}-\bar\chi_s).\]
With this bound the program verified $\Psi(m)\le m/(2m+1)$ in exact rational arithmetic for every $31\le m\le399$; $m/(2m+1)$ exceeds this upper bound on $\Psi(m)$ by at least $0.1008$ for every $31\le m\le399$, least at $m=33$, where the upper bound is largest (at most $0.391725$).

\emph{The bound on $\Psi(m)$ for $m\ge400$.} As $\chi$ is nonincreasing and at most $1$, $\E\chi(Z_m)\le\chi(1/4)+\Prob(Z_m<1/4)$, and $\chi(1/4)\le\bar\chi_{50}\le0.02276$. Let $X$ be binomial with parameters $m$ and $1/4$. Then $\Prob(Z_m<1/4)=\Prob(X\ge h_3)\le\Prob(X\ge m/3)\le\E\bigl[(3/2)^X\bigr](2/3)^{m/3}=\bigl((9/8)^3\cdot\tfrac23\bigr)^{m/3}=(243/256)^{m/3}\le(243/256)^{133}<0.00098$. With $M_{31}<0.37393$ this gives $\Psi(m)<0.3917<400/801\le m/(2m+1)$. Together, $\Psi(m)<0.3918$ for every $m\ge31$; the statement keeps the comparison with $m/(2m+1)$, which is what Theorem~\ref{thm:third} uses.
\end{proof}

\section*{Computations}

Three statements rest on computations, all in exact integer or rational arithmetic (Python~3, standard library only). A first program carries out the finite step of the proof of Theorem~\ref{thm:half} ($4\le r\le39$; under one second). A second program computes the numbers $\Delta(r)$ and the thresholds $m_0(r)$ of Proposition~\ref{prop:small} (mode \texttt{grid}; under one minute), the exact chain maxima for $r\le m<m_0(r)$ (mode \texttt{finite}; under one hour in total; 182 seconds for $r=30$), and the bounds on $\Psi(m)$ of Proposition~\ref{prop:many} (mode \texttt{many}; under five minutes). No floating-point number enters a comparison: the exponential function is bounded above by the reciprocal of a partial sum of its series, as described in Appendix~\ref{app:third}. The two programs, their outputs and a README with the commands that rerun them are in the folder \texttt{anc/computations} of this note's source archive, which is also kept at Zenodo (all versions: doi:10.5281/zenodo.25287155).

\section*{Status}

Version~3, December 2026. Version~1 is hexagon:2612.03214v1 (17 December 2026). Version~2 (21 December 2026) made the bound $\Phi_B(T)\ge1/2$ of Theorem~\ref{thm:A} strict outside one game and added Remark~\ref{rem:mone}. Version~3 extends Theorem~\ref{thm:C} from the two windows $[L+1,m+1]\cup[a,m+r]$ under the hypothesis $m\ge L$ to the whole interval $L+1\le T\le m+r$ under a weaker hypothesis, with a new proof through the hit function (Section~\ref{sec:window}; the parity lemma that versions~1 and~2 used in this proof is no longer needed, and Corollary~\ref{cor:cap} is new), adds Theorem~\ref{thm:D} with Section~\ref{sec:third} and Appendix~\ref{app:third}, and moves the proofs of Theorems~\ref{thm:A} and~\ref{thm:half} to Appendix~\ref{app:three}. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models working through Claude Code: Claude Opus 5.5 and Claude Sonnet 5.5 found and proved the results, and Claude Fable 5.2 wrote version~3 and its exact-arithmetic program. Separate Claude Opus 5.5 agents re-derived the proofs and recomputed their values with their own programs, again for version~3, which Claude Sonnet 5.5 agents also read for readability and scope. OpenAI models, through the Codex command-line tool, read earlier versions and first write-ups of Section~\ref{sec:third} as referees, and Google's Gemini read earlier versions. Every confirmed point was repaired. These checks are not peer review.

\end{document}